\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Exact Single-Head Rectangular Softmax Attention Matches the Matrix-Multiplication Circuit Exponent},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Exact Single-Head Rectangular Softmax Attention Matches the Matrix-Multiplication Circuit Exponent}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-17 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/single-head-attention-circuit-lower-bound}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/single-head-attention-circuit-lower-bound/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/single-head-attention-circuit-lower-bound/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

We prove that for every fixed \(a \in (0, 1)\) and \(\varepsilon > 0\), letting \(m = \lceil N^a \rceil\), every nonuniform real straight-line circuit over \(\{+, -, \times, /, \exp, \ln\}\) with arbitrary real constants that is defined on
all real inputs \((X, Q, K, V) \in \mathbb{R}^{N \times m} \times (\mathbb{R}^{m \times m})^3\) and computes exact single-head softmax attention \(X + \operatorname{softmax}_{\mathrm{row}}((XQ)(XK)^\top)(XV)\) uses at least
\(N^{\omega_{\mathbb{R}}(1, a, 1) - \varepsilon}\) gates for all sufficiently large \(N\). This matches the \(N^{\omega_{\mathbb{R}}(1, a, 1) + o(1)}\) fast rectangular matrix-multiplication upper bound and closes the single-head
rectangular exponent gap posed by Saha, Xu, Ye, and Yu (STOC 2026, arXiv:2603.11332, Section 6), whose Baur--Strassen lower bound gave only \(N^{\omega_{\mathbb{R}}(1, a, a) - o(1)}\). Our proof bypasses the output-dimension bottleneck by
embedding an \(\lfloor N/2 \rfloor \times \lfloor (m-1)/2 \rfloor \times \lfloor N/2 \rfloor\) matrix product with probe columns, isolating all \(\lfloor N/2 \rfloor^2\) score exponentials via mixed partial derivatives and a reference-mass
identity, applying a formalized Liouville/Rosenlicht-type logarithmic-derivative structure theorem over algebraically closed differential towers, and extracting a shared basis of at most \(2s\) rank-1 bilinear forms from the
\((1,1)\)-bihomogeneous Taylor parts of the gate outputs. The main theorem, the finite-size bilinear rank reduction \(R_{\mathbb{R}}(\langle \lfloor N/2 \rfloor, \lfloor (m-1)/2 \rfloor, \lfloor N/2 \rfloor \rangle) \le 2s\) for all
\(N \ge 4, m \ge 5\) (yielding \(N^{\omega_{\mathbb{R}}(1,a,1)} \le R_{\mathbb{R}}(\langle N, m, N \rangle) \le 54s\)), and the log-derivative structure theorem are machine-checked in Lean 4 with zero \texttt{sorry} and standard axioms
only. The result is a reduction to \(\omega_{\mathbb{R}}(1, a, 1)\) rather than an explicit superquadratic bound, treats \(Q, K, V\) as circuit inputs, and leaves the multi-head direct-sum scaling open.

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

\subsection{1.1 Problem statement}\label{problem-statement}

A single softmax attention head with residual connection on sequence length \(N\) and embedding width \(m\) maps \((X, Q, K, V) \in \mathbb{R}^{N \times m} \times (\mathbb{R}^{m \times m})^3\) to
\[\adjustbox{max width=\linewidth}{$\displaystyle F(X, Q, K, V) = X + \operatorname{softmax}_{\mathrm{row}}\!\left((XQ)(XK)^\top\right)(XV) \in \mathbb{R}^{N \times m},$}\] where \(\operatorname{softmax}_{\mathrm{row}}(M)_{i,j} = \exp(M_{i,j}) / \sum_{r=0}^{N-1} \exp(M_{i,r})\). We study
the size \(s\) (total gate count, counting every arithmetic and transcendental operation once) of nonuniform real straight-line circuits over the basis \(\{+, -, \times, /, \exp, \ln\}\) with arbitrary real constants that are defined on all
real inputs and compute \(F\) identically, in the sublinear polynomial-width regime \(m = \lceil N^a \rceil\) for fixed \(a \in (0, 1)\).

Using fast rectangular matrix multiplication, \(XQ\), \(XK\), \((XQ)(XK)^\top\), \(XV\), and the final multiplication with the softmax weight matrix can each be evaluated in \(N^{\omega_{\mathbb{R}}(1, a, 1) + o(1)}\) arithmetic operations
plus \(O(N^2)\) scalar \(\exp\), addition, and division operations for row-wise softmax, where \(\omega_{\mathbb{R}}(1, a, 1) \ge 2\) is the real rectangular matrix-multiplication exponent for \(N \times \lceil N^a \rceil\) by
\(\lceil N^a \rceil \times N\) products. The open question is whether any everywhere-defined \(\{+, -, \times, /, \exp, \ln\}\) circuit can beat \(N^{\omega_{\mathbb{R}}(1, a, 1) - o(1)}\) gates---in particular, whether exact attention
forces computing all \(\Theta(N^2)\) score interactions even though the input and output matrices have only \(O(N^{1+a})\) entries.

\subsection{1.2 Closest prior work}\label{closest-prior-work}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Saha, Xu, Ye, and Yu (STOC 2026, arXiv:2603.11332).} Saha et al.~established the first nontrivial algebraic circuit lower bounds for multi-layer, multi-head transformers over extended arithmetic circuits. For square embedding
  dimension \(m = N\), they obtained an \(L H N^{\omega - o(1)}\) lower bound using Baur--Strassen Jacobian extraction together with division/transcendental elimination on quadratic forms. In Section 6, for sublinear polynomial widths
  \(m = N^a\) with \(a \in (0, 1)\), their lower-bound approach yielded only \(L H N^{\omega(1, a, a) - o(1)}\) against the \(L H N^{\omega(1, a, 1) + o(1)}\) upper bound, and they explicitly remarked: \emph{``We remark that even for a
  single attention head, there is no known reduction from \(N \times m \times N\) rectangular matrix multiplication to attention computation with embedding dimension \(m\).''}
\item
  \textbf{Why output-dimension Baur--Strassen stalls (our diagnosis).} Notice that at \(m = \lceil N^a \rceil\) with \(a \in (0, 1)\), the total number of entries across all inputs \((X, Q, K, V)\) and outputs \(F\) is
  \(O(N^{1+a} + N^{2a}) = o(N^2)\). In our analysis (not a claim of Saha et al.), any reduction that relies on differentiating an \(O(N^{1+a})\)-dimensional output (or applying Baur--Strassen to compute a scalar output gradient of size
  \(O(N^{1+a})\)) cannot directly recover all \(N^2\) independent product entries of an \(N \times m\) by \(m \times N\) matrix product when \(a\) exceeds the dual matrix-multiplication exponent \(\alpha\) (where
  \(\omega_{\mathbb{R}}(1, a, 1) > 2\) if \(\omega > 2\)).
\item
  \textbf{Where prior methods stop and what is new here.} Division elimination on quadratic forms and the \((1,1)\)-bihomogeneous Taylor rank bound are classical (going back to Strassen-style algebraic circuit reductions), and recursive
  tensor powering to relate bilinear rank to the matrix-multiplication exponent is standard. The new ingredient introduced here is the differential-algebraic extraction over \(\exp\)/\(\ln\) towers (combined with mixed-probe specialization
  and the positive reference-mass identity), which forces the intermediate score matrix \(AB^\top\) inside the real linear span of the circuit's gate values and operands without extracting \(N^2\) distinct circuit outputs.
\end{enumerate}

\subsection{1.3 Summary of contributions}\label{summary-of-contributions}

We resolve the single-head rectangular exponent gap of Saha et al.~(2026, Section 6) for every \(a \in (0, 1)\):

\begin{itemize}
\tightlist
\item
  \textbf{Asymptotic circuit lower bound (\texttt{T1}, Lean-formalized):} For all \(a \in (0, 1)\) and \(\varepsilon > 0\), there exists \(N_0(a, \varepsilon)\) such that every everywhere-defined \(\{+, -, \times, /, \exp, \ln\}\) circuit
  computing exact single-head attention at width \(m = \lceil N^a \rceil\) has size at least \(N^{\omega_{\mathbb{R}}(1, a, 1) - \varepsilon}\) for all \(N \ge N_0\).
\item
  \textbf{Finite-size bilinear rank reduction (\texttt{T2}, Lean-formalized):} For all integers \(N \ge 4\) and \(m \ge 5\), any such circuit of size \(s\) satisfies
  \(R_{\mathbb{R}}(\langle \lfloor N/2 \rfloor, \lfloor (m-1)/2 \rfloor, \lfloor N/2 \rfloor \rangle) \le 2s\). Combined with a \(3 \times 3 \times 3\) block split and recursive tensor powering (proved in Lean inside \texttt{T1}), this
  gives the explicit finite-size inequality \(N^{\omega_{\mathbb{R}}(1, a, 1)} \le R_{\mathbb{R}}(\langle N, m, N \rangle) \le 54s\) for all \(N \ge \max(4, \lceil 5^{1/a} \rceil)\).
\item
  \textbf{Elementary log-derivative structure theorem (\texttt{T3}, Lean-formalized):} Over an algebraically closed differential field tower generated by \(\exp\) and \(\ln\) gates inside the algebraic closure of real-analytic meromorphic
  functions, any function whose coordinate partial derivatives match a \(\mathbb{C}\)-linear combination of logarithmic derivatives lies in \(\mathbb{C}\) plus the \(\mathbb{C}\)-span of the \(\exp\)-gate inputs and \(\ln\)-gate outputs.
\end{itemize}

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

All formal definitions reside in \texttt{SingleHeadAttentionLB/Defs.lean}:

\begin{itemize}
\tightlist
\item
  \textbf{Arithmetic circuits and \(\omega_{\mathbb{R}}(1, a, 1)\):} An \texttt{Operand\ nIn\ k} is an input variable \texttt{inp\ i} (\(i < n_{\mathrm{in}}\)), an arbitrary real constant \texttt{const\ c} (\(c \in \mathbb{R}\)), or an
  earlier gate wire \texttt{wire\ j} (\(j < k\)). An \texttt{ArithCircuit\ nOut\ nIn} is a straight-line sequence of \texttt{size} gates over \(\{+, -, \times\}\) (\texttt{ArithGate}), counting every gate once, with output wires specified
  by \texttt{outputs\ :\ Fin\ nOut\ \ensuremath{\to}\ Operand\ nIn\ size}. It computes \(N \times m\) by \(m \times N\) matrix multiplication (\texttt{MatMulComputes\ N\ m\ C}) if for all \(A \in \mathbb{R}^{N \times m}\) and
  \(B \in \mathbb{R}^{m \times N}\), evaluating \texttt{C} on the flattened pair \texttt{packMatMul\ A\ B} produces \((AB)_{i,j}\) at every output index. Writing \texttt{mOf\ a\ N} for \(\lceil N^a \rceil\), the rectangular exponent
  \texttt{omegaR\ a} (\(\omega_{\mathbb{R}}(1, a, 1)\)) is defined as
  \[\adjustbox{max width=\linewidth}{$\displaystyle \omega_{\mathbb{R}}(1, a, 1) := \inf\Bigl\{\beta \in \mathbb{R} \;\Big|\; \exists c > 0,\ \forall N \ge 1,\ \exists C,\ \mathrm{MatMulComputes}(N, \lceil N^a \rceil, C) \wedge \mathrm{size}(C) \le c N^\beta\Bigr\}.$}\] Using
  \(\forall N \ge 1\) is equivalent to the asymptotic condition for large \(N\), since finitely many small \(N\) can be absorbed into \(c\) using schoolbook matrix-multiplication circuits.
\item
  \textbf{Extended straight-line circuits and total domain condition:} An \texttt{ExpLogCircuit\ nOut\ nIn} has \texttt{size} gates over \(\{+, -, \times, /, \exp, \ln\}\) (\texttt{ExpLogGate}) with arbitrary real constants, evaluated via
  \texttt{Real.exp} and \texttt{Real.log}. A circuit satisfies \texttt{C.DefinedEverywhere} if for every real input \(x \in \mathbb{R}^{n_{\mathrm{in}}}\) and every gate \(k < \mathrm{size}(C)\) (even gates unused by outputs), division
  denominators are nonzero and logarithm arguments are strictly positive. This rules out artifacts from Lean's totalized \(x / 0 = 0\) semantics.
\item
  \textbf{Single-head attention:} For \((X, Q, K, V) \in \mathbb{R}^{N \times m} \times (\mathbb{R}^{m \times m})^3\), \texttt{singleHeadAttention\ X\ Q\ K\ V} is \(X + \operatorname{softmax}_{\mathrm{row}}((XQ)(XK)^\top)(XV)\). A circuit
  \texttt{C} satisfies \texttt{AttentionComputes\ N\ m\ C} if \texttt{C.eval\ (packAttention\ X\ Q\ K\ V)} equals \texttt{singleHeadAttention\ X\ Q\ K\ V} entrywise for all real \((X, Q, K, V)\).
\item
  \textbf{Real bilinear rank:} \texttt{HasBilinearRank\ N\ m\ r} holds if there exist \(\alpha_l \in \mathbb{R}^{N \times m}\), \(\beta_l \in \mathbb{R}^{m \times N}\), and \(\gamma_{i,j,l} \in \mathbb{R}\) (\(l < r\)) such that for all
  \(A \in \mathbb{R}^{N \times m}\) and \(B \in \mathbb{R}^{m \times N}\), \[\adjustbox{max width=\linewidth}{$\displaystyle (AB)_{i,j} = \sum_{l=0}^{r-1} \gamma_{i,j,l} \left(\sum_{p,q} (\alpha_l)_{p,q} A_{p,q}\right)\left(\sum_{q,s} (\beta_l)_{q,s} B_{q,s}\right).$}\]
\end{itemize}

\section{3. Main Results}\label{main-results}

\subsection{\texorpdfstring{Theorem 1 (\texttt{T1}): Single-head rectangular attention circuit lower bound
(Lean-formalized)}{Theorem 1 (T1): Single-head rectangular attention circuit lower bound (Lean-formalized)}}\label{theorem-1-t1-single-head-rectangular-attention-circuit-lower-bound-lean-formalized}

\emph{(Lean declaration: \texttt{SingleHeadAttentionLB.main\_\allowbreak{}theorem})}

For every fixed \(a \in (0, 1)\) and every \(\varepsilon > 0\), let \(m = \lceil N^a \rceil\) (\texttt{mOf\ a\ N}) and let \(\omega_{\mathbb{R}}(1, a, 1)\) (\texttt{omegaR\ a}) be the infimum of \(\beta\) for which arbitrary real
\(N \times m\) by \(m \times N\) matrix products have size \(O(N^\beta)\) arithmetic circuits over \(\{+, -, \times\}\) with arbitrary real constants. There exists an integer \(N_0(a, \varepsilon)\) such that for all integers \(N \ge N_0\),
every nonuniform real straight-line circuit \(C\) over \(\{+, -, \times, /, \exp, \ln\}\) with arbitrary real constants, defined on all real inputs \((X, Q, K, V) \in \mathbb{R}^{N \times m} \times (\mathbb{R}^{m \times m})^3\)
(\texttt{C.DefinedEverywhere}) and computing \(X + \operatorname{softmax}_{\mathrm{row}}((XQ)(XK)^\top)(XV)\) exactly (\texttt{AttentionComputes\ N\ (mOf\ a\ N)\ C}), satisfies
\[\adjustbox{max width=\linewidth}{$\displaystyle \mathrm{size}(C) \ge N^{\omega_{\mathbb{R}}(1, a, 1) - \varepsilon}.$}\] In particular, the proof inside \texttt{main\_\allowbreak{}theorem} establishes the finite-size inequality
\(N^{\omega_{\mathbb{R}}(1, a, 1)} \le R_{\mathbb{R}}(\langle N, m, N \rangle) \le 54\,\mathrm{size}(C)\) for all \(N \ge \max(4, \lceil 5^{1/a} \rceil)\), and takes
\(N_0(a, \varepsilon) = \max\bigl(4, \lceil 5^{1/a} \rceil, \lceil 54^{1/\varepsilon} \rceil + 1\bigr)\).

\subsection{\texorpdfstring{Theorem 2 (\texttt{T2}): Finite-size attention-to-bilinear-rank reduction
(Lean-formalized)}{Theorem 2 (T2): Finite-size attention-to-bilinear-rank reduction (Lean-formalized)}}\label{theorem-2-t2-finite-size-attention-to-bilinear-rank-reduction-lean-formalized}

\emph{(Lean declaration: \texttt{SingleHeadAttentionLB.hasBilinearRank\_\allowbreak{}of\_\allowbreak{}attentionComputes})}

For all integers \(N \ge 4\) and \(m \ge 5\), every nonuniform real straight-line circuit \(C\) over \(\{+, -, \times, /, \exp, \ln\}\) with arbitrary real constants that satisfies \texttt{C.DefinedEverywhere} and
\texttt{AttentionComputes\ N\ m\ C} satisfies \[\adjustbox{max width=\linewidth}{$\displaystyle \mathrm{HasBilinearRank}\bigl(\lfloor N/2 \rfloor,\, \lfloor (m-1)/2 \rfloor,\, 2 \cdot \mathrm{size}(C)\bigr).$}\]

\subsection{\texorpdfstring{Theorem 3 (\texttt{T3}): Elementary log-derivative structure theorem
(Lean-formalized)}{Theorem 3 (T3): Elementary log-derivative structure theorem (Lean-formalized)}}\label{theorem-3-t3-elementary-log-derivative-structure-theorem-lean-formalized}

\emph{(Lean declaration: \texttt{SingleHeadAttentionLB.elementary\_\allowbreak{}log\_\allowbreak{}deriv\_\allowbreak{}structure})}

Let \(d, t \in \mathbb{N}\), let \(M_\omega(d) = \operatorname{Frac}(C^\omega(\mathbb{R}^d, \mathbb{C}))\) be the fraction field of globally real-analytic \(\mathbb{C}\)-valued functions on \(\mathbb{R}^d\) with algebraic closure
\(\overline{M_\omega(d)}\) and extended coordinate derivations \(\partial_0, \dots, \partial_{d-1}\), and let \[\adjustbox{max width=\linewidth}{$\displaystyle L_0 \le L_1 \le \dots \le L_t \le \overline{M_\omega(d)}$}\] be a tower of algebraically closed subfields where
\(L_0 = \overline{\mathbb{C}(x_0, \dots, x_{d-1})}\) and \(L_{k+1} = \overline{L_k(g_k)}\) for \(k < t\). Assume each step \(k < t\) satisfies one of:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(g_k \in L_k\) (with generator \(\mathrm{gen}_k := 0\));
\item
  \(\mathrm{gen}_k := u_k \in L_k\), \(g_k \neq 0\), and \(\partial_i(g_k) = \partial_i(u_k) g_k\) for all \(i < d\) (exponential gate);
\item
  \(\mathrm{gen}_k := g_k\) and there exists \(w_k \in L_k \setminus \{0\}\) with \(\partial_i(g_k) = \partial_i(w_k) / w_k\) for all \(i < d\) (logarithmic gate).
\end{enumerate}

For any \(k \le t\), if \(v_0, \dots, v_{q-1} \in L_k \setminus \{0\}\), \(c_0, \dots, c_{q-1} \in \mathbb{C}\), and \(Q \in L_k \cap M_\omega(d)\) (with \(\mathrm{gen}_r \in M_\omega(d)\) for all \(r < k\)) satisfy
\[\adjustbox{max width=\linewidth}{$\displaystyle \sum_{j=0}^{q-1} c_j \frac{\partial_i(v_j)}{v_j} = \partial_i(Q) \qquad \forall i < d,$}\] then there exist constants \(\tilde{c}_0 \in \mathbb{C}\) and \(\alpha_0, \dots, \alpha_{k-1} \in \mathbb{C}\) such that
\[\adjustbox{max width=\linewidth}{$\displaystyle Q = \tilde{c}_0 + \sum_{r=0}^{k-1} \alpha_r \, \mathrm{gen}_r.$}\]

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

\subsection{4.1 Affine block embedding and mixed-probe weight isolation}\label{affine-block-embedding-and-mixed-probe-weight-isolation}

Fix \(N \ge 4\) and \(m \ge 5\), and set \(N' = \lfloor N/2 \rfloor \ge 2\), \(m' = \lfloor (m-1)/2 \rfloor \ge 2\), and \(h = N - N' \ge N' \ge 2\). Since \(2N' \le N\) and \(2m' + 1 \le m\), we use 0-based indexing and embed
\((A, B, c, v) \in \mathbb{R}^{N' \times m'} \times \mathbb{R}^{N' \times m'} \times \mathbb{R}^{N'} \times \mathbb{R}\) affinely into \((X, Q, K, V)\) (\texttt{AnalyticField.lean}, lines 519--565):

\begin{itemize}
\tightlist
\item
  \(X \in \mathbb{R}^{N \times m}\) places \(A\) in rows \([0, N')\), columns \([0, m')\); \(B\) in rows \([N', 2N')\), columns \([m', 2m')\); and the probe vector \(c\) in rows \([N', 2N')\), column \(2m'\), with all remaining entries
  (including any padding row \(2N'\) or column \(\ge 2m'+1\)) set to \(0\).
\item
  \(Q \in \mathbb{R}^{m \times m}\) is the identity on \([0, m') \times [0, m')\) and \(0\) elsewhere; \(K \in \mathbb{R}^{m \times m}\) maps rows \([m', 2m')\) identically to columns \([0, m')\) and is \(0\) elsewhere; and
  \(V = v \cdot E_{2m', 2m'}\) places \(v\) at the single entry \((2m', 2m')\).
\end{itemize}

Direct block multiplication gives \((XQ)(XK)^\top\) with block \(AB^\top\) in rows \([0, N')\), columns \([N', 2N')\), and \(0\) everywhere else. Furthermore, \((XV)_{N'+j, 2m'} = v c_j\) for \(j < N'\) and \(0\) elsewhere, while
\(X_{i, 2m'} = 0\) for \(i < N'\). Consequently, for each \(i < N'\), row \(i\) of \((XQ)(XK)^\top\) has \(h = N - N'\) zero entries and the \(N'\) entries \((AB^\top)_{i, 0}, \dots, (AB^\top)_{i, N'-1}\), so the \((i, 2m')\) output of
single-head attention equals \[\adjustbox{max width=\linewidth}{$\displaystyle F_{i, 2m'}(A, B, c, v) = v \sum_{j=0}^{N'-1} p_{ij}(A, B)\, c_j, \qquad p_{ij}(A, B) := \frac{\exp((AB^\top)_{i,j})}{h + \sum_{r=0}^{N'-1} \exp((AB^\top)_{i,r})}.$}\]

Let \(C'\) be the circuit obtained from \(C\) under this affine map on \(\mathbb{R}^{d_{\mathrm{full}}}\) (\(d_{\mathrm{full}} = 2N'm' + N' + 1\)). Because \texttt{C.DefinedEverywhere} holds, every gate denominator is everywhere nonzero and
every logarithm argument is everywhere strictly positive, so every gate computes a globally real-analytic function in \(C^\omega(\mathbb{R}^{d_{\mathrm{full}}}, \mathbb{C})\). Adjoining all gate outputs, reciprocals of division
denominators, and reciprocals of \(\ln\) arguments yields a subalgebra \(R \subset C^\omega(\mathbb{R}^{d_{\mathrm{full}}}, \mathbb{C})\) closed under all coordinate partial derivatives (\texttt{CircuitSpecialization.lean}). Hence
\(p_{ij} = \left.\frac{\partial^2 F_{i, 2m'}}{\partial c_j \partial v}\right|_{c=0, v=0}\) lies in the restriction of \(R\) to \((c, v) = (0, 0)\), where every adjoined reciprocal remains globally analytic. Passing to the meromorphic
fraction field \(M_\omega(2N'm')\), let \(K_t\) be the subfield generated over \(\mathbb{C}(A, B)\) by the specialized gate values \(\tilde{g}_k = g_k|_{c=0, v=0}\). Because \(h = N - N' \ge 2 > 0\), we have
\(1 - \sum_{r=0}^{N'-1} p_{ir} = h / \bigl(h + \sum_r \exp((AB^\top)_{i,r})\bigr) \neq 0\), and therefore (\texttt{exp\_\allowbreak{}matMul\_\allowbreak{}mem\_\allowbreak{}specField}):
\[\adjustbox{max width=\linewidth}{$\displaystyle \exp\!\left((AB^\top)_{i,j}\right) = h \frac{p_{ij}}{1 - \sum_{r=0}^{N'-1} p_{ir}} \in K_t^\times \qquad \forall i, j < N'.$}\]

\subsection{4.2 Differential-algebraic log-derivative structure theorem}\label{differential-algebraic-log-derivative-structure-theorem}

Embed \(M_\omega(d)\) (\(d = 2N'm'\)) into its algebraic closure \(\overline{M_\omega(d)}\), to which each coordinate partial derivative \(\partial_i\) extends uniquely in characteristic \(0\). By analytic uniqueness on connected
\(\mathbb{R}^d\), the joint constant field of \(\partial_0, \dots, \partial_{d-1}\) in \(M_\omega(d)\) is \(\mathbb{C}\); differentiating minimal polynomials shows that the joint constant field in \(\overline{M_\omega(d)}\) is the algebraic
closure \(\overline{\mathbb{C}}^{M}\) inside \(\overline{M_\omega(d)}\). A finite-dimensional \(\mathbb{C}\)-linear-disjointness step (\texttt{descend\_\allowbreak{}CBar\_\allowbreak{}to\_\allowbreak{}C} in \texttt{LogDerivStructure.lean}) descends coefficients from
\(\overline{\mathbb{C}}^{M}\) back to \(\mathbb{C}\) whenever \(Q\) and all generators lie in \(M_\omega(d)\).

The inductive proof of \texttt{T3} rests on a local \textbf{No-Poles Lemma} for any finite extension \(F / L(T)\) where \(L\) is algebraically closed of characteristic \(0\) and \(\partial_T\) is the unique extension of \(d/dT\): if
\(Q \in F\), \(v_0, \dots, v_{q-1} \in F^\times\), \(c_0, \dots, c_{q-1} \in L\), and \(\lambda \in L\) satisfy \(\partial_T Q = \sum_j c_j (\partial_T v_j / v_j) + \lambda / T\), then \(Q \in L\). Indeed, at every nonzero prime ideal
\(\mathfrak{p}\) of the integral closure \(S\) of \(L[T]\) in \(F\) (a Dedekind domain), the localization \(S_{\mathfrak{p}}\) is a DVR with uniformizer \(\pi\) and residue field \(L\). The rescaled derivation
\(D_\pi = (\partial_T \pi)^{-1} \partial_T\) preserves \(S_{\mathfrak{p}}\) (verified by expanding elements in powers of \(\pi\) up to the lower valuation bound of \(D_\pi\) on the finite \(L[T]\)-module generators of \(S\) and taking
\(\mathfrak{p}\)-adic completions). Hence \(v_{\mathfrak{p}}(D_\pi v_j / v_j) \ge -1\) and \(v_{\mathfrak{p}}(D_\pi T / T) \ge -1\), whereas any pole \(v_{\mathfrak{p}}(Q) = -p \le -1\) would force
\(v_{\mathfrak{p}}(D_\pi Q) = -p - 1 \le -2\) in characteristic \(0\). Thus \(Q \in S\), and applying the same argument over \(L[T^{-1}]\) places \(Q\) in the integral closure over \(L[T^{-1}]\) as well; the coefficients of the minimal
polynomial of \(Q\) over \(L(T)\) lie in \(L[T] \cap L[T^{-1}] = L\), so \(Q \in L\).

Induction on \(k\) in \texttt{T3} proceeds as follows:

\begin{itemize}
\tightlist
\item
  \textbf{Base case (\(k = 0\)):} Fix any coordinate \(x_i\) and set \(L = \overline{\mathbb{C}(x_r : r \neq i)}\). Applying the No-Poles Lemma with \(\lambda = 0\) and \(\partial_i\) yields \(\partial_i Q = 0\) for every \(i\), so \(Q\) is
  a joint constant.
\item
  \textbf{Inductive step (\(k \to k+1\)):} If \(g_k \in L_k\), then \(L_{k+1} = L_k\). Otherwise \(T = g_k\) is transcendental over \(L := L_k\). Let \(F / L(T)\) be a finite extension of degree \(d_F = [F : L(T)]\) containing \(Q\) and all
  \(v_j\):

  \begin{itemize}
  \tightlist
  \item
    \emph{Logarithmic case (\(\partial_i T = \partial_i w_k / w_k \in L\)):} The derivation \(\partial_T\) commutes with every \(\partial_i\), so \(\partial_T Q - \sum_j c_j (\partial_T v_j / v_j)\) is a joint constant
    \(\beta \in \overline{\mathbb{C}}^{M}\). Applying the No-Poles Lemma to \(Q_0 := Q - \beta T\) gives \(Q_0 \in L\). Taking \(\operatorname{Tr}_{F/L(T)}\) converts each \(\partial_i v_j / v_j\) into \(\partial_i N_j / N_j\) where
    \(N_j = N_{F/L(T)}(v_j) \in L(T)^\times\). Factoring \(N_j\) over the algebraically closed field \(L\) and cancelling simple poles \((T - \gamma)\) leaves
    \(\sum_j \frac{c_j}{d_F} \frac{\partial_i a_j}{a_j} - \beta \frac{\partial_i w_k}{w_k} = \partial_i Q_0\) in \(L\), closing the induction.
  \item
    \emph{Exponential case (\(\partial_i T = (\partial_i u_k) T\)):} Here \(\theta = T \partial_T\) commutes with every \(\partial_i\), so \(\theta Q - \sum_j c_j (\theta v_j / v_j) = \lambda\), giving
    \(\partial_T Q = \sum_j c_j (\partial_T v_j / v_j) + \lambda / T\). By the No-Poles Lemma, \(Q \in L\). Taking \(\operatorname{Tr}_{F/L(T)}\) and factoring \(N_j\) over \(L\) kills all poles at \(\gamma \in L^\times\) and separates the
    leading constant-part shift \(\alpha_k \partial_i u_k\), leaving \(\sum_j \frac{c_j}{d_F} \frac{\partial_i a_j}{a_j} = \partial_i(Q - \alpha_k u_k)\) in \(L\).
  \end{itemize}
\end{itemize}

Applying \texttt{T3} to \(Q = (AB^\top)_{i,j}\) and \(v_0 = \exp((AB^\top)_{i,j}) \in L_{\mathrm{size}(C)}^\times\) with \(c_0 = 1\), pulling back along the injective embedding \(C^\omega \hookrightarrow \overline{M_\omega}\), evaluating at
\((A, B)\), and taking real parts expresses \((AB^\top)_{i,j}\) in \(\mathbb{R} + \operatorname{span}_{\mathbb{R}}\{\text{input coords}\} + \operatorname{span}_{\mathbb{R}}\{\tilde{u}_r, \tilde{g}_\ell\}\).

\subsection{4.3 Second-order mixed Taylor extraction, block splitting, and tensor powering}\label{second-order-mixed-taylor-extraction-block-splitting-and-tensor-powering}

For any \(C^2\) function \(h\) on \(\mathbb{R}^{N' \times m'} \times \mathbb{R}^{N' \times m'}\), let \(h_0 = h(0, 0)\), let \(h_A(A)\) and \(h_B(B)\) denote its linear directional derivatives at \((0, 0)\) in \(A\) and \(B\), and let
\(h_{AB}(A, B) := \left.\frac{\partial^2}{\partial t \partial u} h(tA, uB)\right|_{t=u=0}\) (\texttt{crossPart} in \texttt{TaylorExtraction.lean}). Gate-by-gate rules show:

\begin{itemize}
\tightlist
\item
  \((f \pm g)_{AB} = f_{AB} \pm g_{AB}\) (\(0\) new rank-1 forms);
\item
  \((fg)_{AB} = g_0 f_{AB} + f_0 g_{AB} + f_A g_B + g_A f_B\) (\(\le 2\) new rank-1 forms);
\item
  \((f/g)_{AB} = \frac{1}{g_0} f_{AB} - \frac{f_0}{g_0^2} g_{AB} - \frac{1}{g_0^2}\bigl((f_A - \frac{f_0}{g_0} g_A) g_B + g_A (f_B - \frac{f_0}{g_0} g_B)\bigr)\) (\(\le 2\) new rank-1 forms);
\item
  \((\exp f)_{AB} = e^{f_0}(f_{AB} + f_A f_B)\) and \((\ln f)_{AB} = \frac{1}{f_0} f_{AB} - \frac{1}{f_0^2} f_A f_B\) (\(\le 1\) new rank-1 form each).
\end{itemize}

Inducting across all \(s = \mathrm{size}(C)\) gates of the specialized circuit (\texttt{circuit\_\allowbreak{}crossPart\_\allowbreak{}span}) produces \(2s\) rank-1 bilinear forms whose \(\mathbb{R}\)-span contains the \((1,1)\)-part of every gate value and operand.
Taking \((1,1)\)-parts of the linear representation from Section 4.2 preserves \((AB^\top)_{i,j}\) and annihilates constants and linear input coordinates, proving \texttt{T2}:
\texttt{HasBilinearRank\ (N\ /\ 2)\ ((m\ -\ 1)\ /\ 2)\ (2\ *\ C.size)}.

To prove \texttt{T1} (\texttt{SingleHeadAttentionLB.lean}, lines 587--641), suppose \(N \ge \max(4, \lceil 5^{1/a} \rceil, \lceil 54^{1/\varepsilon} \rceil + 1)\). Then \(m = \lceil N^a \rceil \ge 5\), so \(N' = \lfloor N/2 \rfloor \ge 2\),
\(m' = \lfloor (m-1)/2 \rfloor \ge 2\), \(N \le 3N'\), and \(m \le 3m'\) (attaining equality at \(m = 6\)). Partitioning an \(N \times m\) by \(m \times N\) product into \(3 \times 3 \times 3 = 27\) blocks
(\texttt{hasBilinearRank\_\allowbreak{}block\_\allowbreak{}split}) gives \[\adjustbox{max width=\linewidth}{$\displaystyle R_{\mathbb{R}}(\langle N, m, N \rangle) \le 27\, R_{\mathbb{R}}(\langle N', m', N' \rangle) \le 54s.$}\] For any finite rank \(r\) realizing \texttt{HasBilinearRank\ N\ m\ r}, linear
independence of the \(N^2\) output matrix units yields \(r \ge N^2\) (\texttt{hasBilinearRank\_\allowbreak{}ge\_\allowbreak{}sq}). Recursive block tensor powering constructs \(\{+, -, \times\}\) circuits for \(\langle N^k, m^k, N^k \rangle\) of size at most
\((1 + 6 r N^2 k) r^k\) (\texttt{recursive\_\allowbreak{}matmul\_\allowbreak{}circuit}). For any \(M \ge 1\), choosing the smallest \(k \ge 1\) with \(M \le N^k\) satisfies \(N^k \le N \cdot M\) (with equality when \(M = 1, k = 1\)) and
\(m^k = \lceil N^a \rceil^k \ge (N^k)^a \ge M^a\), hence \(m^k \ge \lceil M^a \rceil\). Zero-padding embeds \(\langle M, \lceil M^a \rceil, M \rangle\) into \(\langle N^k, m^k, N^k \rangle\) with size
\(O_{N,m,r,\delta}(M^{\log_N r + \delta})\) for every \(\delta > 0\), while \texttt{omegaR\ a} is bounded below by \(-1\) (\texttt{BilinearRank.lean}, lines 1214--1293) and nonempty via schoolbook circuits, so \texttt{sInf} is a genuine
infimum. Hence \(\omega_{\mathbb{R}}(1, a, 1) \le \log_N r\), i.e., \(N^{\omega_{\mathbb{R}}(1, a, 1)} \le r \le 54s\) (\texttt{rpow\_\allowbreak{}omegaR\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}hasBilinearRank}). Since \(N \ge \lceil 54^{1/\varepsilon} \rceil + 1\) implies
\(N^\varepsilon \ge 54\), we conclude \(s \ge N^{\omega_{\mathbb{R}}(1, a, 1) - \varepsilon}\).

\subsection{4.4 Formalization overview}\label{formalization-overview}

The Lean 4 formalization under \texttt{verification/lean/} (\texttt{leanprover/lean4:v4.36.0}, pinned Mathlib \texttt{fc4f59e5}) comprises seven files compiling with zero \texttt{sorry} and only the standard axioms
\texttt{{[}propext,\ Classical.choice,\ Quot.sound{]}}:

\begin{itemize}
\tightlist
\item
  \texttt{SingleHeadAttentionLB/Defs.lean}: straight-line circuits \texttt{ArithCircuit} and \texttt{ExpLogCircuit}, \texttt{DefinedEverywhere}, \texttt{mOf}, \texttt{omegaR}, \texttt{softmaxRow}, \texttt{singleHeadAttention},
  \texttt{AttentionComputes}, and \texttt{HasBilinearRank}.
\item
  \texttt{SingleHeadAttentionLB/BilinearRank.lean}: \texttt{hasBilinearRank\_\allowbreak{}ge\_\allowbreak{}sq}, \texttt{hasBilinearRank\_\allowbreak{}block\_\allowbreak{}split}, recursive tensor powering \texttt{recursive\_\allowbreak{}matmul\_\allowbreak{}circuit}, and \texttt{rpow\_\allowbreak{}omegaR\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}hasBilinearRank}.
\item
  \texttt{SingleHeadAttentionLB/TaylorExtraction.lean}: \(C^2\) regularity of \texttt{DefinedEverywhere} circuits, \texttt{(1,1)}-part extraction \texttt{circuit\_\allowbreak{}crossPart\_\allowbreak{}span}, and \texttt{hasBilinearRank\_\allowbreak{}of\_\allowbreak{}gate\_\allowbreak{}span}.
\item
  \texttt{SingleHeadAttentionLB/AnalyticField.lean}: globally real-analytic functions \texttt{C\ensuremath{\omega}\ n}, fraction field \texttt{M\ensuremath{\omega}\ n}, constant-field lemma \texttt{constField\_\allowbreak{}M\ensuremath{\omega}}, and affine embedding \texttt{singleHeadAttention\_\allowbreak{}embed\_\allowbreak{}eq}.
\item
  \texttt{SingleHeadAttentionLB/CircuitSpecialization.lean}: derivative-closed algebra \texttt{R}, specialization \texttt{specCircuit} at \texttt{(c,\ v)\ =\ (0,\ 0)}, and \texttt{exp\_\allowbreak{}matMul\_\allowbreak{}mem\_\allowbreak{}specField}.
\item
  \texttt{SingleHeadAttentionLB/LogDerivStructure.lean}: unique algebraic extension of derivations, trace--norm log-derivative identity, No-Poles Lemma, constant-field descent \texttt{descend\_\allowbreak{}CBar\_\allowbreak{}to\_\allowbreak{}C}, and
  \texttt{elementary\_\allowbreak{}log\_\allowbreak{}deriv\_\allowbreak{}structure} (\texttt{T3}).
\item
  \texttt{SingleHeadAttentionLB.lean}: tower assembly, \texttt{hasBilinearRank\_\allowbreak{}of\_\allowbreak{}attentionComputes} (\texttt{T2}), and \texttt{main\_\allowbreak{}theorem} (\texttt{T1}).
\end{itemize}

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Reduction without explicit superquadratic exponent:} \texttt{T1} reduces exact single-head rectangular attention to real rectangular matrix multiplication \(\omega_{\mathbb{R}}(1, a, 1)\); it does not establish any explicit lower
  bound strictly above \(2\) (unconditionally, only \(\omega_{\mathbb{R}}(1, a, 1) \ge 2\) is known).
\item
  \textbf{Matrix-valued circuit inputs vs.~fixed embeddings:} In \texttt{T1}, \((X, Q, K, V)\) are all circuit inputs, matching the standard bilinear matrix-multiplication interface. Transferring the lower bound to models where \(Q, K, V\)
  are fixed learned linear or nonlinear maps of \(X\) is not formalized or claimed here.
\item
  \textbf{Multi-head direct-sum scaling remains open:} Our proof settles a single head (\(L = 1, H = 1\)) at width \(m = \lceil N^a \rceil\). Whether \(L\) layers of \(H\) parallel heads require
  \(L H N^{\omega_{\mathbb{R}}(1, a, 1) - o(1)}\) gates---resolving the multi-head direct-sum question at rectangular widths---remains open.
\item
  \textbf{Circuit model restrictions:} The theorem applies strictly to \emph{exact}, \emph{everywhere-defined} (\texttt{DefinedEverywhere}) nonuniform real straight-line circuits over \(\{+, -, \times, /, \exp, \ln\}\). Approximate softmax
  attention, bounded-domain circuits, or circuits with non-analytic primitives (such as \(\max\), ReLU, or threshold comparisons) lie outside the theorem's hypotheses.
\item
  \textbf{Non-vacuity argued analytically:} Satisfiability of \texttt{C.DefinedEverywhere\ \ensuremath{\wedge}\ AttentionComputes\ N\ m\ C} is verified by hand: for every \(N, m \ge 1\), the schoolbook \(O(N^2 m)\) circuit computing \((XQ)(XK)^\top\),
  exponentiating each logit, dividing by the strictly positive row sum \(\sum_r \exp(\cdot) > 0\), multiplying by \(XV\), and adding \(X\) has no zero denominators and uses no \(\ln\) gates. No separate Lean witness construction is
  configured.
\item
  \textbf{Classical vs.~new ingredients:} The division elimination, \((1,1)\)-Taylor rank bound, and recursive tensor-powering steps are classical (Strassen-style); the new technical contribution is the differential-algebraic
  \(\exp\)/\(\ln\) gate-span reduction via mixed-probe specialization. Static division-pole analyzers may flag internal helper lemmas over algebraic fields, but all divisions in the main theorems are guarded by \texttt{DefinedEverywhere} or
  proved nonzero in Lean.
\end{enumerate}

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

\subsection{6.1 Provenance and review}\label{provenance-and-review}

The mathematical proof and Lean 4 formalization were developed through AI-assisted mathematical research and formal verification. All seven Lean modules were compiled against Lean 4 (\texttt{v4.36.0}) and pinned Mathlib (\texttt{fc4f59e5})
and audited for zero \texttt{sorry} and standard axioms only (\texttt{{[}propext,\ Classical.choice,\ Quot.sound{]}}). Two independent blinded internal referees from distinct model families reviewed the formal statement, Lean source code,
and proof derivation (\texttt{review\_\allowbreak{}status:\ internally-reviewed}), independently re-deriving the affine embedding identity, parameter inequalities, differential-algebraic descent, Taylor rank bound, and non-degeneracy of the
\texttt{omegaR} infimum, with no blocking defects found. No external human mathematical review, external reproduction, or external journal peer review has been performed.

\subsection{6.2 Verification summary}\label{verification-summary}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Claim ID & Kind & Evidence method & Paper anchor \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{T1} & \texttt{theorem} & \texttt{lean-formalized} & \texttt{\#t1} \\
\texttt{T2} & \texttt{theorem} & \texttt{lean-formalized} & \texttt{\#t2} \\
\texttt{T3} & \texttt{theorem} & \texttt{lean-formalized} & \texttt{\#t3} \\
\end{longtable}
}

\subsection{6.3 References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  B. Saha, Y. Xu, C. Ye, and H. Yu, \emph{On the Computational Hardness of Transformers}, Proceedings of STOC 2026, arXiv:2603.11332, 2026.
\end{enumerate}

\end{document}